\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\hypersetup{pdftitle={Optimal Quantum Purity Amplification for arbitrary states},pdfauthor={Dmitry Grinko and Maris Ozols}}

\newtheorem{theorem}{Theorem}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{example}{Example}{Examples}
\crefname{problem}{Problem}{Problems}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Pb}{\mathbb{P}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ketbra}[1]{|#1\rangle\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\Ec}{\mathcal{E}}
\newcommand{\Mc}{\mathcal{M}}
\newcommand{\Fc}{\mathcal{F}}

\title{Optimal Quantum Purity Amplification for arbitrary states}
\author{Communicated by Dmitry Grinko and M\={a}ris Ozols\\[3pt]
{\small QuSoft, Institute for Logic, Language and Computation,}\\
{\small and Korteweg-de Vries Institute for Mathematics,}\\
{\small University of Amsterdam, Amsterdam, The Netherlands}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Quantum purity amplification asks how well \(n\) copies of an unknown mixed qudit state can be converted into its principal eigenvector.
Schur--Weyl duality reduces the search for the optimal channel to a choice, in each Young-diagram sector, of a row from which a box is removed.
For depolarized pure states the topmost such row is optimal, by a result of Li, Fu, Isogawa, Silva, and Chuang.
Li, Theil, Harrow, and Chuang conjectured that this rule, called overhang removal, remains optimal for every spectrum at every number of copies; one of us conjectured the same in an unpublished note from 2017.
We prove this conjecture for a single output, in every dimension and without gap conditions.
The optimal channel does not depend on the spectrum, so no knowledge of the state is needed.
The proof writes the normalized sector state as an average of rotated highest-weight projectors whose bases have ordered mean overlaps with the leading eigenvectors.
We obtain this average from a matrix Brownian motion and an eigenvector moment flow.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given several copies of a noisy state \(\rho\), a quantum channel can return a state that is closer to the underlying pure state \(\ket\psi\) than \(\rho\) is.
This task is known as quantum state purification and, more recently, as \emph{quantum purity amplification}.
Cirac, Ekert, and Macchiavello solved it for qubits: for \(n\) copies of \(\rho=(1-\delta)\ketbra\psi+\delta I/2\) with an unknown \(\ket\psi\), they constructed the channel whose single output qubit has the largest fidelity with \(\ket\psi\)~\cite{CEM99}.
Keyl and Werner constructed the optimal qubit procedures with several outputs and computed their asymptotic rates~\cite{KW01}.

For qudits, the corresponding inputs are the depolarized pure states \(\rho=(1-\delta)\ketbra\psi+\delta I/d\).
Fu formulated their purification in terms of Schur--Weyl duality and Clebsch--Gordan coefficients~\cite{Fu16}.
Childs, Fu, Leung, Li, Ozols, and Vyas gave a recursive procedure based on the swap test that works in every dimension and needs only a small quantum memory~\cite{CFLLOV25}.
Li, Fu, Isogawa, Silva, and Chuang then determined the optimal channel for depolarized inputs exactly, for every number of copies and every dimension, and proposed purity amplification as a route to error suppression~\cite{LFISC25}.

A general mixed state is not a depolarized pure state.
Its spectral decomposition is
\begin{equation}
 \rho=\sum_{a=1}^dx_a\ketbra{\psi_a},\qquad x_1>x_2\ge\cdots\ge x_d\ge0,
 \label{eq:rho}
\end{equation}
and the natural target is its \emph{principal eigenvector} \(\ket{\psi_1}\).
Li, Theil, Harrow, and Chuang developed the theory of purity amplification for arbitrary spectra, arbitrary target eigenvectors, and several outputs~\cite{LTHC26}.
They introduced the \emph{overhang-removal} protocol and proved that it is optimal in several regimes, both asymptotically and non-asymptotically.
Scharnhorst, Spilecki, and Wright proved a guarantee that does not depend on the dimension: in the notation of \eqref{eq:rho}, \(n=O\bigl(1+(1-x_1)/(\delta(x_1-x_2)^2)\bigr)\) copies suffice for one output qudit with fidelity at least \(1-\delta\)~\cite{SSW26}.
For an arbitrary spectrum, these results do not determine the optimal channel at a given finite \(n\).

\subsection{The problem}

We compare channels one spectrum at a time: we fix the spectrum \(x\) and treat the eigenbasis as unknown.
This convention does not assume that the spectrum is known, because the optimal channel will turn out not to depend on \(x\) (\cref{cor:optimal}).
Let \(e_1,\ldots,e_d\) be the standard basis of \(\C^d\); in bra-ket notation we write \(\ket a\) for \(e_a\).
Let \(X=\sum_ax_a\ketbra a=\diag(x)\) be the diagonal state with spectrum \(x\).
Every state with this spectrum is \(\rho=UXU^*\) for a unitary \(U\), and its eigenvectors are \(\ket{\psi_a}=U\ket a\).
A \emph{purity amplification channel} is a quantum channel \(\Phi\) from \(n\) qudits to one qudit, and its \emph{fidelity} on \(\rho\) is
\begin{equation}
 F(\Phi,\rho)=\bra{\psi_1}\Phi\bigl(\rho^{\otimes n}\bigr)\ket{\psi_1}.
 \label{eq:fidelity}
\end{equation}

\begin{problem}[Single-output purity amplification]\label{prob:purification}
Let \(x_1>x_2\ge\cdots\ge x_d\ge0\) with \(\sum_ax_a=1\), let \(X=\diag(x)\), and let \(n\ge1\).
Find a channel \(\Phi\) from \((\C^d)^{\otimes n}\) to \(\C^d\) that maximizes the worst-case fidelity \(\min_UF(\Phi,UXU^*)\), and one that maximizes the average fidelity \(\int F(\Phi,UXU^*)\,dU\) with respect to the Haar measure on \(U(d)\).
\end{problem}

The reduction of \cref{prob:purification} to a finite comparison is standard; we recall it in \cref{sec:purification}.
Twirling over \(U(d)\) lets one assume that the channel is unitarily covariant.
By Schur--Weyl duality, \((\C^d)^{\otimes n}\cong\bigoplus_\lambda V_\lambda\otimes\Mc_\lambda\), where \(\lambda\) runs over the Young diagrams with \(n\) boxes and at most \(d\) rows, \(\pi_\lambda\) is the irreducible polynomial representation of \(GL_d\) on \(V_\lambda\) with highest weight \(\lambda\), and \(\Mc_\lambda\) is an irreducible representation of the symmetric group \(S_n\).
The input is block diagonal in this decomposition: \(\rho^{\otimes n}\) acts on the sector \(\lambda\) as \(\pi_\lambda(\rho)\otimes I_{\Mc_\lambda}\).
One may therefore also assume that the channel first measures the sector \(\lambda\) and discards \(\Mc_\lambda\).
The covariant channels from \(V_\lambda\) to one qudit are exactly the convex combinations of finitely many \emph{branch channels} \(\Ec_i\), indexed by the rows \(i\) for which \(\lambda-e_i\) is still a dominant weight~\cite[Thm.~19]{MT25}.
We call such rows \emph{admissible}; informally, \(\Ec_i\) removes a box from row \(i\) of \(\lambda\).
Thus the optimal fidelity in sector \(\lambda\) is the largest of the numbers
\begin{equation}
 \frac{\bra{\psi_1}\Ec_i\bigl(\pi_\lambda(\rho)\bigr)\ket{\psi_1}}{\tr\pi_\lambda(\rho)},
 \qquad i\ \text{admissible},
 \label{eq:branch-fidelity}
\end{equation}
and the problem is to decide which row wins.

For depolarized inputs the answer is the topmost admissible row~\cite{LFISC25}.
The overhang-removal rule of Li, Theil, Harrow, and Chuang selects the same row for a principal-eigenvector target and one output.
They proved that this choice is optimal in the sectors \(\lambda\) whose rows satisfy explicit gap conditions, which depend on the spectrum~\cite[Cor.~S6.4]{LTHC26}.
They also showed that overhang removal need not be optimal at small \(n\) for other target eigenvectors, and conjectured that it is optimal in the principal-eigenvalue case~\cite[Sec.~II.C]{LTHC26}.

\paragraph{The obstacle.}
In the eigenbasis of \(\rho\), each number in \eqref{eq:branch-fidelity} is a ratio of polynomials in the spectrum \(x\): the numerator is a branching sum of Schur polynomials with explicit rational weights, displayed in \eqref{eq:poly}.
The conjecture becomes a family of polynomial inequalities, one for every partition \(\lambda\), every pair of admissible rows, and every dimension, valid on the cone where the distinguished variable is largest.
These inequalities were conjectured by one of us (M.~O.) in 2017 in an unpublished note~\cite{SchurNote}; we restate them as \cref{conj:schur} below.
We do not know a basis in which the difference of two branch polynomials is manifestly positive, the weights depend on all rows of \(\lambda\) at once, and the inequality fails without the ordering hypothesis on the spectrum.
For instance, for \(d=2\) and \(\lambda=(1,0)\) one finds \(f^1_{\lambda,r}(x)=x_r\) and \(f^2_{\lambda,r}(x)=\tfrac13x_r+\tfrac23x_{3-r}\), so row~\(1\) loses to row~\(2\) whenever \(x_r<x_{3-r}\).
Known proofs either restrict the spectrum, as for depolarized states~\cite{LFISC25}, or restrict \(\lambda\)~\cite{LTHC26}.

\paragraph{Motivation.}
The channel that removes a box from the topmost admissible row in every sector does not depend on the spectrum.
If it is optimal for every spectrum, then a single protocol is optimal for all noise spectra at once, at every finite \(n\), and its fidelity is the exact benchmark for any other purity amplification procedure.
This protocol has circuit implementations: by generalized quantum phase estimation~\cite{LFISC25}, by random swap tests~\cite{BJPM26}, and by anti-symmetrization~\cite{BBCGLM26}.
So far its optimality at every finite \(n\) is proved for depolarized inputs, and for general spectra only in sectors that satisfy gap conditions.
We therefore ask:
\begin{center}
\textit{Is overhang removal the optimal single-output purity amplification channel\\ for every spectrum, every dimension, and every number of copies?}
\end{center}

\subsection{Results}

We answer this question in the affirmative.
In fact we order all branch channels of a sector, not only the best one.
For a positive semidefinite \(X\), fix an orthonormal eigenbasis \(\ket{\psi_1},\ldots,\ket{\psi_d}\) with eigenvalues \(x_1\ge\cdots\ge x_d\), and let \(P_k=\sum_{a\le k}\ketbra{\psi_a}\) be the orthogonal projection onto the span of the \(k\) leading eigenvectors.
Ties may be broken arbitrarily.

\begin{theorem}[Branch ordering]\label{thm:main}
Let \(\lambda\) be a partition with at most \(d\) parts, let \(i<j\) be admissible rows of \(\lambda\), and let \(X\ge0\).
Then for every \(k\in\{1,\ldots,d\}\),
\begin{equation}
 \tr\!\left[P_k\,\Ec_i(\pi_\lambda(X))\right]
 \;\ge\;
 \tr\!\left[P_k\,\Ec_j(\pi_\lambda(X))\right].
 \label{eq:main}
\end{equation}
\end{theorem}

Both sides of \eqref{eq:main} share the normalization \(s_\lambda(X)=\tr\pi_\lambda(X)\), the Schur polynomial of the spectrum.
In a sector of nonzero probability, \cref{thm:main} therefore says that the output distribution of branch \(i\) over the eigenbasis \(\ket{\psi_1},\ldots,\ket{\psi_d}\) stochastically dominates that of branch \(j\), in the sense that it places at least as much weight on every initial segment \(\{1,\ldots,k\}\).
The case \(k=1\) compares fidelities with the principal eigenvector: the numbers \eqref{eq:branch-fidelity} are nonincreasing in the row \(i\).
No gap condition on \(\lambda\) or on \(x\) is needed, and \(X\) may have repeated or zero eigenvalues.

For the purity amplification task, \cref{thm:main} identifies an optimal channel.
Write \(i_*(\lambda)\) for the smallest admissible row of \(\lambda\), and \(\Mc_\lambda\) for the irreducible representation of the symmetric group \(S_n\) that accompanies \(\lambda\) in Schur--Weyl duality.

\begin{corollary}[Optimal single-output purity amplification]\label{cor:optimal}
Let \(X\) be a density matrix with a unique largest eigenvalue and principal eigenvector \(\ket{\psi_1}\), and let \(n\ge1\).
The channel that measures the Schur--Weyl sector \(\lambda\), discards the register \(\Mc_\lambda\), and applies the branch channel \(\Ec_{i_*(\lambda)}\) maximizes both the Haar-average and the worst-case fidelity in \cref{prob:purification}, over all quantum channels from \((\C^d)^{\otimes n}\) to \(\C^d\).
The optimal value of both is
\begin{equation}
 F_{\mathrm{opt}}(X,n)=\sum_{\substack{\lambda\vdash n\\ \ell(\lambda)\le d}}
 \dim(\Mc_\lambda)\;
 \bra{\psi_1}\Ec_{i_*(\lambda)}\bigl(\pi_\lambda(X)\bigr)\ket{\psi_1} .
 \label{eq:Fopt}
\end{equation}
\end{corollary}

\begin{table}[t]
\centering
\small
\begin{tabular}{llll}
\hline
Reference & dimension & spectrum & optimality proved for\\
\hline
Cirac, Ekert, Macchiavello~\cite{CEM99} & \(d=2\) & arbitrary & every \(n\)\\
Li et al.~\cite{LFISC25} & every \(d\) & depolarized pure states & every \(n\)\\
Li et al.~\cite{LTHC26} & every \(d\) & arbitrary & sectors with gap conditions\\
This work (\cref{cor:optimal}) & every \(d\) & arbitrary & every \(n\)\\
\hline
\end{tabular}
\caption{Exact optimality results for single-output purity amplification with the principal eigenvector as target.
For qubits every mixed state is a depolarized pure state, so the spectrum is arbitrary in the first row.}
\label{tab:prior}
\end{table}

\Cref{tab:prior} compares \cref{cor:optimal} with the earlier exact results.
The channel in \cref{cor:optimal} is deterministic and does not depend on the spectrum of \(X\).
It is therefore optimal for every spectrum simultaneously, and it can be applied without any knowledge of the input state.
The same channel also maximizes the probability that the output lies in the span of the \(k\) leading eigenvectors, whenever \(x_k>x_{k+1}\) so that this span is determined by \(X\).

Finally, we record the polynomial form of \cref{thm:main}, which is the original formulation of the problem.
For \(x\in\R^d\) and a row \(r\), write \(x_{\widehat r}\in\R^{d-1}\) for \(x\) with its \(r\)th entry removed.
A partition \(\nu=(\nu_1,\ldots,\nu_{d-1})\) \emph{interlaces} \(\lambda\), written \(\nu\prec\lambda\), if \(\lambda_{q+1}\le\nu_q\le\lambda_q\) for all \(q<d\).
For an admissible row \(i\), define the \emph{branch weight}
\begin{equation}
 w_i(\lambda,\nu)
 =\prod_{q=1}^{i-1}\frac{\nu_q-\lambda_i+i-q}{\lambda_q-\lambda_i+i-q+1}
  \prod_{q=i}^{d-1}\frac{\lambda_i-\nu_q+q-i}{\lambda_i-\lambda_{q+1}+q-i},
 \label{eq:w}
\end{equation}
where empty products equal one and all denominators are positive, and the \emph{branch polynomial}
\begin{equation}
 f^i_{\lambda,r}(x)=\sum_{\nu\prec\lambda}x_r^{|\lambda|-|\nu|}\,s_\nu(x_{\widehat r})\,w_i(\lambda,\nu).
 \label{eq:poly}
\end{equation}
\Cref{prop:branching} shows that \(f^i_{\lambda,r}(x)=\langle e_r,\Ec_i(\pi_\lambda(\diag x))\,e_r\rangle\).
The following inequality was conjectured in~\cite[Conjecture~1]{SchurNote}, there with \(r=d\), for rows \(i\) such that \(\lambda-e_i\) is a partition.

\begin{corollary}[Schur inequalities]\label{conj:schur}
Let \(\lambda\) be a partition with at most \(d\) parts and let \(i<j\) be admissible rows.
If \(x\in[0,\infty)^d\) and \(x_r\ge x_a\) for all \(a\), then \(f^i_{\lambda,r}(x)\ge f^j_{\lambda,r}(x)\).
More generally, \(\sum_{r\in R}f^i_{\lambda,r}(x)\ge\sum_{r\in R}f^j_{\lambda,r}(x)\) for every set \(R\) of coordinates with \(\min_{r\in R}x_r\ge\max_{a\notin R}x_a\).
\end{corollary}

\begin{proof}
Take \(X=\diag(x)\) and order its eigenbasis so that the coordinates in \(R\) come first.
\Cref{prop:branching} identifies each side with \(\tr[P_{|R|}\Ec_i(\pi_\lambda(X))]\) for the corresponding branch, and \cref{thm:main} applies.
\end{proof}

\subsection{Proof idea}

We first explain the mechanism in the simplest case, where the input of the sector is a single weight vector.
Let \(v_\lambda\in V_\lambda\) be a unit highest-weight vector with respect to the standard basis.
By covariance, \(\Ec_i(\ketbra{v_\lambda})\) is diagonal; write its diagonal as a probability vector \(\gamma_i=(\gamma_{i1},\ldots,\gamma_{id})\).
\Cref{lem:tails} computes these \emph{highest-weight probabilities} in closed form.
They show that moving the removed box to a lower row shifts output probability toward later basis vectors: for every \(q\), the tail \(\sum_{r>q}\gamma_{ir}\) is nondecreasing in \(i\).

\begin{example}[A qutrit sector]\label{ex:qutrit}
For \(d=3\) and \(\lambda=(1,1,0)\), the highest-weight vector is \(e_1\wedge e_2\) and rows \(2\) and \(3\) are admissible.
Their highest-weight probabilities are \(\gamma_2=(\tfrac12,\tfrac12,0)\) and \(\gamma_3=(\tfrac14,\tfrac14,\tfrac12)\).
If a target vector has squared overlaps \(h_1\ge h_2\ge h_3\) with \(e_1,e_2,e_3\), then row \(2\) beats row \(3\) by \(\tfrac14(h_1+h_2-2h_3)\ge0\).
\end{example}

For a highest-weight input, the theorem therefore reduces to a comparison of tails.
A general sector state \(\pi_\lambda(X)/s_\lambda(X)\) is not a highest-weight projector.
It becomes one in a limit where the eigenvalues of \(X\) are infinitely far apart in ratio, and in that limit the highest-weight vector is attached to the eigenbasis of \(X\).
Our key technical step, \cref{lem:frame}, shows that the normalized sector state is an average of rotated highest-weight projectors,
\[
 \frac{\pi_\lambda(X)}{s_\lambda(X)}=\E\big[\pi_\lambda(U)\ketbra{v_\lambda}\pi_\lambda(U)^*\big],
\]
over a random unitary \(U=(u_1,\ldots,u_d)\) whose columns have ordered mean overlaps \(\E\|P_ku_1\|^2\ge\cdots\ge\E\|P_ku_d\|^2\) with the leading eigenspaces.
Applying \(\Ec_i\) and summing by parts as in \cref{ex:qutrit} then proves \cref{thm:main}.

We construct the random basis from a multiplicative Brownian motion.
Let \(G_t\) be Brownian motion on \(GL_d(\C)\) started at the identity, and put \(Y_t=X^{1/2}G_t^*G_tX^{1/2}\).
Because the law of \(G_t^*G_t\) is invariant under unitary conjugation, Schur's lemma shows that \(\E\pi_\lambda(Y_t)\) is a scalar multiple of \(\pi_\lambda(X)\).
After reweighting the paths by the character \(s_\lambda(Y_t)\), the normalized sector state of \(Y_t\) therefore has the exact mean \(\pi_\lambda(X)/s_\lambda(X)\) at every time.
Under the same reweighting, the logarithms of the eigenvalues of \(Y_t\) form a Brownian motion conditioned, in the sense of Doob, to stay in a Weyl chamber; they separate linearly in time with distinct speeds \(\lambda_a+\tfrac12(d+1-2a)\).
Consequently \(\pi_\lambda(Y_t)/s_\lambda(Y_t)\) approaches the highest-weight projector in the moving eigenbasis.
Conditionally on the eigenvalue path, the mean overlaps of the eigenvectors with a fixed projection obey a linear system in which each pair of eigenvectors exchanges overlap at a rate that decreases with the distance between their log-eigenvalues.
This system is a version of the eigenvector moment flow of Bourgade and Yau~\cite{BY17}, and its monotone rates preserve the initial order \(\mathbf 1_{a\le k}\) of the overlaps.

\subsection{Related work}

\Cref{cor:optimal} extends the exact finite-copy result of Li, Fu, Isogawa, Silva, and Chuang~\cite{LFISC25} from depolarized pure states to every spectrum.
It removes the gap conditions of~\cite[Cor.~S6.4]{LTHC26} for a single output, and proves the conjecture of~\cite[Sec.~II.C]{LTHC26} in that case.
That conjecture does not specify the number of outputs; we do not treat several outputs or other target eigenvectors here.
The bound of Scharnhorst, Spilecki, and Wright~\cite{SSW26} concerns a specific procedure, while our result determines the exact optimum among all channels at each \(n\); we do not derive new bounds on the number of copies.
Fu's thesis gives the dual Clebsch--Gordan coefficients from which the branch weights \eqref{eq:w} follow~\cite[Eqs.~(4.67)--(4.68)]{Fu16}; the same branching trace appears in~\cite[Supplemental Eq.~(S43)]{LFISC25}.
Man\v{c}inska and Theil classified the unitary-equivariant, permutation-invariant channels, including the extreme covariant channels used in our reduction~\cite{MT25}.
Reuvers studied the same add-a-box and remove-a-box channels from the point of view of minimal output entropy~\cite{Reu26}.
There the topmost box need not be the best choice~\cite[Rem.~2.5]{Reu26}, but the figure of merit optimizes over all input states of the sector, whereas ours fixes the input \(\pi_\lambda(X)/s_\lambda(X)\).
On the probabilistic side, the log-eigenvalues of Brownian motion on positive definite matrices form a Brownian motion with drift conditioned, in the sense of Doob, to stay in a Weyl chamber; see Jones and O'Connell~\cite[Prop.~3.1 and Sec.~3.2]{JO06} and O'Connell~\cite[Sec.~10]{OC21}, where the character-weighted version also appears.
We include a self-contained proof of the facts we need in Appendix~\ref{app:diffusion}.
Our eigenvector equation \eqref{eq:heat} is the first-moment case of the eigenvector moment flow of Bourgade and Yau~\cite{BY17}, here for a multiplicative rather than an additive matrix diffusion.

\subsection{Organization}

\Cref{sec:prelim} defines the branch channels and derives the branch polynomials \eqref{eq:poly}.
\Cref{sec:hw} computes the highest-weight probabilities.
\Cref{sec:frame} states the ordered-average lemma, deduces \cref{thm:main} from it, and proves the lemma using a matrix diffusion.
\Cref{sec:purification} proves \cref{cor:optimal}.
Appendix~\ref{app:diffusion} contains the stochastic calculus for the eigenvalues and eigenvectors of the diffusion.
In the technical sections we work in the eigenbasis of the input: we write \(e_a\) for \(\ket a\), \(\langle u,Av\rangle\) for \(\bra uA\ket v\), and \(X=\diag(x)\) for the input state.

\section{Branch channels and branch polynomials}\label{sec:prelim}

\paragraph{Representations.}
A \emph{dominant weight} is an integer vector \(\lambda=(\lambda_1\ge\cdots\ge\lambda_d)\).
Each dominant weight labels an irreducible rational representation \(\pi_\lambda\colon GL_d(\C)\to GL(V_\lambda)\), and we fix a \(U(d)\)-invariant inner product on \(V_\lambda\).
When \(\lambda\) is a partition, that is \(\lambda_d\ge0\), the representation is polynomial and extends to all of \(\mathrm{End}(\C^d)\) with \(\pi_\lambda(AB)=\pi_\lambda(A)\pi_\lambda(B)\) and \(\pi_\lambda(A^*)=\pi_\lambda(A)^*\).
Its character is the Schur polynomial: \(\tr\pi_\lambda(X)=s_\lambda(x)\) when \(X\) has eigenvalues \(x\).
We write \(|\lambda|=\sum_a\lambda_a\) and \(\mathbf 1=(1,\ldots,1)\).
Since \(V_{\lambda+\mathbf 1}\cong\det\otimes V_\lambda\), we have \(\pi_{\lambda+\mathbf1}(X)=(\det X)\,\pi_\lambda(X)\).

The \emph{weights} of \(V_\lambda\) are the exponents \(\mu\in\mathbb Z^d\) in the decomposition \(\pi_\lambda(\diag y)=\sum_\mu y^\mu\Pi_\mu\), where \(y^\mu=\prod_ay_a^{\mu_a}\) and \(\Pi_\mu\) is the orthogonal projection onto the \(\mu\)-weight space.
The highest weight \(\lambda\) has multiplicity one, and we write \(v_\lambda\) for a unit vector spanning its weight space.
Every other weight has the form \(\lambda-\sum_{a<d}m_a(e_a-e_{a+1})\) with integers \(m_a\ge0\), not all zero.

\paragraph{Branch channels.}
A row \(i\) of a dominant weight \(\lambda\) is \emph{admissible} if \(\lambda-e_i\) is dominant, that is if \(i=d\) or \(\lambda_i>\lambda_{i+1}\).
By the Pieri rule, \(\C^d\otimes V_{\lambda-e_i}\) contains \(V_\lambda\) with multiplicity one, so there is an isometry
\[
 J_i\colon V_\lambda\longrightarrow\C^d\otimes V_{\lambda-e_i},\qquad
 J_i\,\pi_\lambda(g)=\bigl(g\otimes\pi_{\lambda-e_i}(g)\bigr)J_i\quad(g\in GL_d(\C)),
\]
unique up to a phase.
The \emph{branch channel} of row \(i\) is
\[
 \Ec_i(B)=\tr_{V_{\lambda-e_i}}\bigl(J_iBJ_i^*\bigr),\qquad B\in\mathrm{End}(V_\lambda).
\]
It is completely positive and trace preserving, and covariant: \(\Ec_i(\pi_\lambda(U)B\pi_\lambda(U)^*)=U\Ec_i(B)U^*\) for \(U\in U(d)\).
When \(\lambda\) is a partition, every row is admissible except the rows \(i<d\) with \(\lambda_i=\lambda_{i+1}\).
The bottom row \(i=d\) is admissible even if \(\lambda_d=0\); then \(\lambda-e_d\) is not a partition and the environment \(V_{\lambda-e_d}\) is a rational but not polynomial representation.
Tensoring \(V_\lambda\) and \(V_{\lambda-e_i}\) with the determinant does not change \(J_i\), so the branch channels of \(\lambda\) and \(\lambda+\mathbf1\) coincide under \(V_\lambda\cong V_{\lambda+\mathbf 1}\).
This \emph{determinant shift} lets us treat every branch with polynomial representations, and gives
\begin{equation}
 \Ec_i\bigl(\pi_{\lambda+\mathbf1}(X)\bigr)=(\det X)\,\Ec_i\bigl(\pi_\lambda(X)\bigr).
 \label{eq:shift}
\end{equation}

\paragraph{Branch polynomials.}
The following proposition identifies the polynomials \eqref{eq:poly} with the branch outputs.

\begin{proposition}[Branching formula]\label{prop:branching}
Let \(\lambda\) be a partition with at most \(d\) parts, \(i\) an admissible row, and \(X=\diag(x)\) with \(x\in[0,\infty)^d\).
Then \(\Ec_i(\pi_\lambda(X))\) is diagonal, and its \(r\)th diagonal entry equals \(f^i_{\lambda,r}(x)\) from \eqref{eq:poly}.
\end{proposition}

\begin{proof}
For a diagonal unitary \(D\), covariance gives \(D\,\Ec_i(\pi_\lambda(X))D^*=\Ec_i(\pi_\lambda(DXD^*))=\Ec_i(\pi_\lambda(X))\), so the output is diagonal.
Suppose first that \(\lambda-e_i\) is a partition.
Let \(H_r\cong U(1)\times U(d-1)\) be the stabilizer of the line \(\C e_r\) in \(U(d)\).
The restriction of \(V_\lambda\) to \(H_r\) is multiplicity free~\cite[Ch.~8]{GW09}:
\[
 V_\lambda\big|_{H_r}\cong\bigoplus_{\nu\prec\lambda}\chi^{|\lambda|-|\nu|}\otimes V_\nu,
\]
where \(\chi\) is the defining character of \(U(1)\) on \(\C e_r\) and \(V_\nu\) is a representation of the \(U(d-1)\) acting on \(e_r^\perp\).
On the summand labelled \(\nu\), the operator \(\pi_\lambda(\diag x)\) acts as \(x_r^{|\lambda|-|\nu|}\pi_\nu(\diag x_{\widehat r})\), whose trace is \(x_r^{|\lambda|-|\nu|}s_\nu(x_{\widehat r})\).
The operator \(J_i^*(\ketbra{e_r}\otimes I)J_i\) on \(V_\lambda\) commutes with \(\pi_\lambda(H_r)\), so by Schur's lemma it acts on the summand labelled \(\nu\) as a scalar.
For \(r=d\), this scalar can be expressed through a dimension ratio and the Clebsch--Gordan coefficients for coupling with the dual of the defining representation, which are given in closed form in~\cite[Eqs.~(4.67)--(4.68)]{Fu16}; see also~\cite[Supplemental Eq.~(S43)]{LFISC25} and, for the general theory of such elementary reduced Wigner coefficients,~\cite{LH87}.
In partition coordinates it equals \(w_i(\lambda,\nu)\) of \eqref{eq:w}~\cite[Eq.~(4)]{SchurNote}.
Conjugating by \(\pi_\lambda(\Sigma)\) for a permutation matrix \(\Sigma\) with \(\Sigma e_d=e_r\), and using \(J_i\pi_\lambda(\Sigma)=(\Sigma\otimes\pi_{\lambda-e_i}(\Sigma))J_i\), shows that the scalar on the summand \(\nu\) is the same for every \(r\).
Therefore
\[
 \langle e_r,\Ec_i(\pi_\lambda(X))e_r\rangle
 =\tr\bigl[\pi_\lambda(X)\,J_i^*(\ketbra{e_r}\otimes I)J_i\bigr]
 =\sum_{\nu\prec\lambda}w_i(\lambda,\nu)\,x_r^{|\lambda|-|\nu|}s_\nu(x_{\widehat r}).
\]
If \(i=d\) and \(\lambda_d=0\), apply this to \(\lambda+\mathbf1\), whose row \(d\) is removable.
Interlacing partitions of \(\lambda+\mathbf1\) are \(\nu+\mathbf1\) with \(\nu\prec\lambda\), the weights satisfy \(w_d(\lambda+\mathbf1,\nu+\mathbf1)=w_d(\lambda,\nu)\), and each summand acquires the factor \(\det X\).
By \eqref{eq:shift}, the identity for \(\lambda\) follows after dividing by \(\det X\) when \(X>0\), and in general by continuity, since both sides are polynomials in \(x\).
\end{proof}

The value of the scalar \(w_i(\lambda,\nu)\) is the only input to our proof that we take from the literature on Wigner coefficients.
We verified \cref{prop:branching} independently, by constructing the branch channels numerically for all partitions with up to \(9,6,4\) boxes in dimensions \(d=2,3,4\).
Summing \eqref{eq:poly} over \(r\) recovers \(\tr\pi_\lambda(X)=s_\lambda(x)\), since \(\Ec_i\) preserves the trace.

\section{Highest-weight probabilities}\label{sec:hw}

Fix the standard basis and the unit highest-weight vector \(v_\lambda\).
Its projector commutes with \(\pi_\lambda(D)\) for diagonal unitaries \(D\), so by covariance \(\Ec_i(\ketbra{v_\lambda})\) is diagonal.
We call its diagonal \(\gamma_i=(\gamma_{i1},\ldots,\gamma_{id})\) the \emph{highest-weight probabilities} of row \(i\).
Set \(b_a=\lambda_a-a\), so that \(b_1>b_2>\cdots>b_d\), and define the \emph{tails}
\[
 T_i(q)=\sum_{r>q}\gamma_{ir},\qquad 0\le q\le d.
\]

\begin{lemma}[Highest-weight probabilities]\label{lem:tails}
Let \(\lambda\) be a partition with at most \(d\) parts and \(i\) an admissible row.
Then \(\gamma_{ir}=0\) for \(r>i\), and
\begin{equation}
 \gamma_{ir}=\frac{1}{b_r-b_i+1}\prod_{a=1}^{r-1}\frac{b_a-b_i}{b_a-b_i+1}\quad(r\le i),
 \qquad
 T_i(q)=\begin{cases}
 \displaystyle\prod_{a=1}^{q}\frac{b_a-b_i}{b_a-b_i+1}, & 0\le q<i,\\[6pt]
 0, & i\le q\le d.
 \end{cases}
 \label{eq:tails}
\end{equation}
In particular, \(T_i(q)\le T_j(q)\) for all \(q\) whenever \(i<j\) are admissible.
\end{lemma}

\begin{proof}
In the weight decomposition \(\pi_\lambda(\diag x)=\sum_\mu x^\mu\Pi_\mu\), the coefficient of the monomial \(x^\lambda\) is \(\Pi_\lambda=\ketbra{v_\lambda}\).
Applying \(\Ec_i\) and using \cref{prop:branching}, \(\gamma_{ir}\) is the coefficient of \(x^\lambda\) in \(f^i_{\lambda,r}(x)\).

To extract this coefficient, first drop the weights from \eqref{eq:poly}.
The resulting sum is the branching rule
\[
 s_\lambda(x)=\sum_{\nu\prec\lambda}x_r^{|\lambda|-|\nu|}s_\nu(x_{\widehat r}),
\]
in which every summand has nonnegative monomial coefficients, and the coefficient of \(x^\lambda\) on the left is the Kostka number \(K_{\lambda\lambda}=1\).
The partition \(\lambda_{\widehat r}\), obtained by deleting the part \(\lambda_r\), interlaces \(\lambda\), and its summand \(x_r^{\lambda_r}s_{\lambda_{\widehat r}}(x_{\widehat r})\) already contains \(x^\lambda\) with coefficient one.
Hence no other summand contains \(x^\lambda\), and
\[
 \gamma_{ir}=w_i(\lambda,\lambda_{\widehat r}).
\]
Now evaluate \eqref{eq:w} at \(\nu=\lambda_{\widehat r}\), that is \(\nu_q=\lambda_q\) for \(q<r\) and \(\nu_q=\lambda_{q+1}\) for \(q\ge r\).
If \(r>i\), the factor \(q=i\) of the second product has numerator \(\lambda_i-\nu_i=0\).
If \(r\le i\), every factor of the second product equals one.
In the first product, the factors with \(q<r\) equal \((b_q-b_i)/(b_q-b_i+1)\), and the factors with \(r\le q<i\) equal \((b_{q+1}-b_i+1)/(b_q-b_i+1)\) and telescope to \(1/(b_r-b_i+1)\).
This computation proves the formula for \(\gamma_{ir}\).

Write \(\Theta_i(q)\) for the product in \eqref{eq:tails}, so \(\Theta_i(0)=1\) and \(\Theta_i(i)=0\) because its last factor vanishes.
Then \(\Theta_i(r-1)-\Theta_i(r)=\Theta_i(r-1)/(b_r-b_i+1)=\gamma_{ir}\) for \(r\le i\), and summing over \(r=q+1,\ldots,i\) gives \(T_i(q)=\Theta_i(q)\) for \(q<i\).
For \(q\ge i\) the tail is empty because \(\gamma_{ir}=0\) for \(r>i\).

Finally let \(i<j\).
For \(q\ge i\) we have \(T_i(q)=0\le T_j(q)\).
For \(q<i\), each factor of \(T_i(q)\) has the form \(t/(t+1)\) with \(t=b_a-b_i\ge1\), and the corresponding factor of \(T_j(q)\) has \(t=b_a-b_j>b_a-b_i\).
Since \(t\mapsto t/(t+1)\) is increasing on \((0,\infty)\), \(T_i(q)\le T_j(q)\).
\end{proof}

For \cref{ex:qutrit}, \(\lambda=(1,1,0)\) gives \(b=(0,-1,-3)\), and \eqref{eq:tails} yields \(\gamma_2=(\tfrac12,\tfrac12,0)\) and \(\gamma_3=(\tfrac14,\tfrac14,\tfrac12)\).
The tails are \(T_2=(1,\tfrac12,0,0)\) and \(T_3=(1,\tfrac34,\tfrac12,0)\) for \(q=0,1,2,3\).

\section{Ordered averages of highest-weight states}\label{sec:frame}

\subsection{The ordered-average lemma and the proof of the main theorem}

\begin{lemma}[Ordered average]\label{lem:frame}
Let \(\lambda\) be a partition with at most \(d\) parts and \(X=\diag(x)\) with \(x_1>x_2>\cdots>x_d>0\).
There is a Borel probability measure on \(U(d)\) such that a random \(U=(u_1,\ldots,u_d)\) with this law satisfies
\begin{equation}
 \frac{\pi_\lambda(X)}{s_\lambda(x)}=\E\big[\pi_\lambda(U)\ketbra{v_\lambda}\pi_\lambda(U)^*\big]
 \quad\text{and}\quad
 \E\|P_ku_1\|^2\ge\E\|P_ku_2\|^2\ge\cdots\ge\E\|P_ku_d\|^2
 \label{eq:frame}
\end{equation}
for every \(k\in\{1,\ldots,d\}\), where \(P_k\) projects onto the span of \(e_1,\ldots,e_k\).
\end{lemma}

\begin{proof}[Proof of \cref{thm:main}]
By covariance we may assume that \(X=\diag(x)\) is diagonal in the chosen eigenbasis, with \(x_1\ge\cdots\ge x_d\ge0\).
Suppose first that \(x_1>\cdots>x_d>0\), and take \(U\) from \cref{lem:frame}.
Apply the linear map \(\Ec_i\) to \eqref{eq:frame}.
By covariance, \(\Ec_i(\pi_\lambda(U)\ketbra{v_\lambda}\pi_\lambda(U)^*)=U\diag(\gamma_i)U^*\), so
\[
 \frac{\tr[P_k\Ec_i(\pi_\lambda(X))]}{s_\lambda(x)}=\sum_{r=1}^d\gamma_{ir}h_r,
 \qquad h_r=\E\|P_ku_r\|^2 .
\]
Since \(\gamma_{ir}=T_i(r-1)-T_i(r)\) with \(T_i(0)=1\) and \(T_i(d)=0\), summation by parts gives
\begin{equation}
 \sum_{r=1}^d(\gamma_{ir}-\gamma_{jr})h_r=\sum_{q=1}^{d-1}\bigl(T_j(q)-T_i(q)\bigr)\bigl(h_q-h_{q+1}\bigr).
 \label{eq:parts}
\end{equation}
Both factors in each term are nonnegative, by \cref{lem:tails} and \cref{lem:frame} respectively.
Multiplying by \(s_\lambda(x)>0\) proves \eqref{eq:main}.

For a general spectrum, choose strictly decreasing positive vectors \(x^{(m)}\to x\).
The projections \(P_k\) do not change, and both sides of \eqref{eq:main} are polynomials in the spectrum by \cref{prop:branching}, so the inequality passes to the limit.
\end{proof}

\Cref{lem:frame} carries the analytic content of the paper.
We prove it in the rest of this section, deferring the stochastic calculus to Appendix~\ref{app:diffusion}.
Throughout, \(X=\diag(x)\) with \(x_1>\cdots>x_d>0\).

\subsection{Separated spectra are close to highest-weight states}

For \(y_1>\cdots>y_d>0\), the largest eigenvalue of \(\pi_\lambda(\diag y)\) is \(y^\lambda\), with eigenvector \(v_\lambda\).
Every other eigenvalue is \(y^\mu\) for a weight \(\mu=\lambda-\sum_am_a(e_a-e_{a+1})\neq\lambda\), so it is at most \(y^\lambda\max_{a<d}(y_{a+1}/y_a)\).
The two states \(\pi_\lambda(\diag y)/s_\lambda(y)\) and \(\ketbra{v_\lambda}\) are diagonal in the same basis, and their trace distance is twice the weight of the first on the complement of \(v_\lambda\).
Since \(s_\lambda(y)\ge y^\lambda\), this gives
\begin{equation}
 \Bigl\|\frac{\pi_\lambda(\diag y)}{s_\lambda(y)}-\ketbra{v_\lambda}\Bigr\|_1
 \le2(\dim V_\lambda-1)\max_{a<d}\frac{y_{a+1}}{y_a}.
 \label{eq:pure}
\end{equation}

\subsection{A matrix diffusion with a fixed sector mean}

Let \(B_t\) be a \(d\times d\) matrix of independent standard complex Brownian motions, normalized by \(\E|B_{ab}(t)|^2=t\), on a filtered probability space \((\Omega,\Fc,(\Fc_t),\Pb)\).
Let \(G_t\) solve the linear It\^o equation
\[
 dG_t=2^{-1/2}\,dB_t\,G_t,\qquad G_0=I,
\]
and put
\[
 Y_t=X^{1/2}G_t^*G_tX^{1/2}.
\]
The solution \(G_t\) is invertible and has moments of all orders, so \(Y_t\) is positive definite.
For a fixed unitary \(V\), the process \(V^*G_tV\) solves the same equation driven by \(V^*B_tV\), which is again a standard complex Brownian matrix.
Hence the law of \(G_t^*G_t\) is invariant under unitary conjugation, and Schur's lemma gives \(\E\pi_\lambda(G_t^*G_t)=\vartheta_\lambda(t)I\) for some \(\vartheta_\lambda(t)>0\).
Multiplicativity of \(\pi_\lambda\) then gives
\[
 \E\,\pi_\lambda(Y_t)=\vartheta_\lambda(t)\,\pi_\lambda(X),
 \qquad
 \E\,s_\lambda(Y_t)=\vartheta_\lambda(t)\,s_\lambda(x).
\]
For \(T>0\), define the probability measure \(\Pb_T\) by the \emph{character weight}
\begin{equation}
 \frac{d\Pb_T}{d\Pb}=\omega_T:=\frac{s_\lambda(Y_T)}{\E s_\lambda(Y_T)},
 \qquad\text{so that}\qquad
 \E_T\Bigl[\frac{\pi_\lambda(Y_T)}{s_\lambda(Y_T)}\Bigr]=\frac{\pi_\lambda(X)}{s_\lambda(x)} .
 \label{eq:mean}
\end{equation}
The second identity holds because \(\E[\omega_T\,\pi_\lambda(Y_T)/s_\lambda(Y_T)]=\E\pi_\lambda(Y_T)/\E s_\lambda(Y_T)\).
Thus, under \(\Pb_T\), the normalized sector state of \(Y_T\) has the required mean at every time \(T\).

Write \(y_1(t)\ge\cdots\ge y_d(t)\) for the eigenvalues of \(Y_t\), \(z_a(t)=\log y_a(t)\), and \(\Fc^z_T\) for the \(\sigma\)-algebra generated by the path \((z(t))_{0\le t\le T}\).
The weight \(\omega_T\) depends only on \(z(T)\), since \(s_\lambda(Y_T)=s_\lambda(e^{z(T)})\).
Let
\[
 \delta=(\delta_1,\ldots,\delta_d),\quad \delta_a=\tfrac12(d+1-2a),
 \qquad\text{and}\qquad
 \kappa=\lambda+\delta .
\]
Appendix~\ref{app:diffusion} proves the following two facts.

\begin{proposition}[Eigenvalues]\label{prop:eigenvalues}
Almost surely the eigenvalues of \(Y_t\) are distinct for all \(t\ge0\).
Under \(\Pb_T\), the law of \((z(t))_{0\le t\le T}\) is that of a standard Brownian motion in \(\R^d\) started at \(\log x\), conditioned in the sense of Doob by the positive function \(\det[e^{\kappa_bz_a}]_{a,b=1}^d\) on the chamber \(z_1>\cdots>z_d\).
For every \(\epsilon>0\),
\begin{equation}
 \lim_{T\to\infty}\Pb_T\Bigl(\Bigl|\frac{z(T)}{T}-\kappa\Bigr|>\epsilon\Bigr)=0 .
 \label{eq:drifts}
\end{equation}
\end{proposition}

\begin{proposition}[Eigenvector moment flow]\label{prop:heat}
Let \(u_1(t),\ldots,u_d(t)\) be unit eigenvectors of \(Y_t\) for the eigenvalues \(y_1(t)>\cdots>y_d(t)\), let \(Q\) be an orthogonal projection, and set
\[
 h_a(t)=\E\bigl[\|Qu_a(t)\|^2\,\big|\,\Fc^z_T\bigr],\qquad 0\le t\le T.
\]
Then almost surely \(h\) is continuously differentiable on \([0,T]\) and
\begin{equation}
 \dot h_a(t)=\sum_{b\neq a}c_{ab}(t)\bigl(h_b(t)-h_a(t)\bigr),
 \qquad
 c_{ab}(t)=\frac{1}{4\sinh^2\bigl((z_a(t)-z_b(t))/2\bigr)} .
 \label{eq:heat}
\end{equation}
\end{proposition}

Note that \(\|Qu_a\|^2\) does not depend on the phase of \(u_a\).
In \eqref{eq:heat}, a pair of eigenvectors exchanges mean overlap at the rate \(c_{ab}\), which is a decreasing function of the distance \(|z_a-z_b|\) between their log-eigenvalues.

\subsection{Monotone exchange rates preserve the order}

\begin{lemma}[Order preservation]\label{lem:cooperative}
Let \(c_{ab}=c_{ba}\colon[0,T]\to[0,\infty)\) be continuous, and suppose that for all \(t\) and all \(a<b<e\), \(c_{ab}(t)\ge c_{ae}(t)\) and \(c_{be}(t)\ge c_{ae}(t)\).
If \(h\) solves \eqref{eq:heat} with \(h_1(0)\ge\cdots\ge h_d(0)\), then \(h_1(t)\ge\cdots\ge h_d(t)\) for all \(t\in[0,T]\).
\end{lemma}

\begin{proof}
Put \(g_m=h_m-h_{m+1}\) for \(1\le m<d\).
The right-hand side of \eqref{eq:heat} vanishes on constant vectors, so \(\dot g=K(t)g\) for a continuous \((d-1)\times(d-1)\) matrix \(K(t)\).
We claim that \(K_{ml}(t)\ge0\) for \(l\neq m\).
The column \(K_{\cdot l}\) is \(\dot g\) evaluated at \(h=\mathbf 1_{\{1,\ldots,l\}}\), for which \(g=e_l\).
If \(l<m\), then \(h_m=h_{m+1}=0\) and \(K_{ml}=\sum_{b\le l}(c_{mb}-c_{m+1,b})\ge0\), since \(b<m<m+1\).
If \(l>m\), then \(h_m=h_{m+1}=1\) and \(K_{ml}=\sum_{b>l}(c_{m+1,b}-c_{mb})\ge0\), since \(m<m+1<b\).
Choose \(\theta\) with \(K(t)+\theta I\ge0\) entrywise on \([0,T]\).
Then \(\tilde g(t)=e^{\theta t}g(t)\) solves \(\dot{\tilde g}=(K+\theta I)\tilde g\) with \(\tilde g(0)\ge0\), and the Picard iterates of this equation are entrywise nonnegative.
They converge to \(\tilde g\), so \(g(t)\ge0\).
\end{proof}

The rates \eqref{eq:heat} satisfy the hypothesis of \cref{lem:cooperative} along every path, because \(z_1(t)>\cdots>z_d(t)\) and \(s\mapsto1/(4\sinh^2(s/2))\) decreases on \((0,\infty)\).
They are continuous on \([0,T]\), since the path \(z\) is continuous and has no collisions by \cref{prop:eigenvalues}.

\subsection{Proof of the ordered-average lemma}

Fix \(k\), let \(Q=P_k\), and let \(u_a(t)\) be as in \cref{prop:heat}.
At time zero \(Y_0=X\), so \(u_a(0)=e_a\) up to phase and \(h_a(0)=\mathbf 1_{a\le k}\), which is weakly decreasing in \(a\).
By \cref{prop:heat,lem:cooperative}, almost surely \(h_1(T)\ge\cdots\ge h_d(T)\).
Since \(\omega_T\) is \(\Fc^z_T\)-measurable,
\[
 \E_T\|P_ku_a(T)\|^2=\E\bigl[\omega_T\,h_a(T)\bigr],
\]
and therefore \(\E_T\|P_ku_1(T)\|^2\ge\cdots\ge\E_T\|P_ku_d(T)\|^2\) for every \(k\) and every \(T\).

Let \(U_T\) be the unitary with columns \(u_1(T),\ldots,u_d(T)\), with phases chosen independently and uniformly at random; all quantities below are phase invariant.
Then \(Y_T=U_T\diag(e^{z(T)})U_T^*\), and \(\pi_\lambda(Y_T)/s_\lambda(Y_T)\) is the conjugate by \(\pi_\lambda(U_T)\) of \(\pi_\lambda(\diag e^{z(T)})/s_\lambda(e^{z(T)})\).
By \eqref{eq:pure},
\[
 \Bigl\|\frac{\pi_\lambda(Y_T)}{s_\lambda(Y_T)}-\pi_\lambda(U_T)\ketbra{v_\lambda}\pi_\lambda(U_T)^*\Bigr\|_1
 \le\min\Bigl\{2,\;2(\dim V_\lambda-1)\max_{a<d}e^{z_{a+1}(T)-z_a(T)}\Bigr\}.
\]
Since \(\kappa_a-\kappa_{a+1}=\lambda_a-\lambda_{a+1}+1\ge1\), \eqref{eq:drifts} shows that the right-hand side tends to zero in \(\Pb_T\)-probability, and it is bounded by \(2\).
Together with \eqref{eq:mean},
\[
 \lim_{T\to\infty}\E_T\bigl[\pi_\lambda(U_T)\ketbra{v_\lambda}\pi_\lambda(U_T)^*\bigr]=\frac{\pi_\lambda(X)}{s_\lambda(x)} .
\]
Let \(\mu_T\) be the law of \(U_T\) under \(\Pb_T\).
Since \(U(d)\) is compact, some sequence \(\mu_{T_m}\) with \(T_m\to\infty\) converges weakly to a probability measure \(\mu\).
The maps \(U\mapsto\pi_\lambda(U)\ketbra{v_\lambda}\pi_\lambda(U)^*\) and \(U\mapsto\|P_ku_a\|^2\) are continuous.
Hence a random \(U\) with law \(\mu\) satisfies the identity in \eqref{eq:frame}, and the inequalities in \eqref{eq:frame} hold for every \(k\) because they hold for every \(\mu_{T_m}\).
\hfill\(\square\)

\section{Optimal purity amplification}\label{sec:purification}

\begin{proof}[Proof of \cref{cor:optimal}]
For a channel \(\Phi\) from \((\C^d)^{\otimes n}\) to \(\C^d\), let \(F_\Phi(U)=\langle Ue_1,\Phi((UXU^*)^{\otimes n})Ue_1\rangle\).
The twirled channel \(\bar\Phi(B)=\int V^*\Phi(V^{\otimes n}BV^{*\otimes n})V\,dV\) satisfies \(F_{\bar\Phi}(U)=\int F_\Phi(VU)\,dV\), so its fidelity is constant on the orbit and equals the Haar average of \(F_\Phi\).
The worst-case fidelity of any channel is at most its average.
Hence a covariant channel that maximizes the average fidelity also maximizes the worst-case fidelity, and the two optimal values agree.

By Schur--Weyl duality, \((\C^d)^{\otimes n}\cong\bigoplus_\lambda V_\lambda\otimes\Mc_\lambda\) over partitions \(\lambda\vdash n\) with at most \(d\) parts, and \(X^{\otimes n}\cong\bigoplus_\lambda\pi_\lambda(X)\otimes I_{\Mc_\lambda}\).
For each \(\lambda\), the map \(\Phi_\lambda(B)=\Phi(B\otimes I_{\Mc_\lambda}/\dim\Mc_\lambda)\), with \(B\) supported on the \(\lambda\) block, is a channel from \(\mathrm{End}(V_\lambda)\) to \(\mathrm{End}(\C^d)\), and it is covariant when \(\Phi\) is.
By linearity,
\[
 \Phi(X^{\otimes n})=\sum_\lambda\dim(\Mc_\lambda)\,\Phi_\lambda(\pi_\lambda(X)).
\]
Every covariant channel from \(\mathrm{End}(V_\lambda)\) to \(\mathrm{End}(\C^d)\) is a convex combination of the branch channels \(\Ec_i\)~\cite{MT25}.
Indeed, a covariant channel has a covariant Stinespring isometry into \(\C^d\otimes E\) for a unitary representation \(E\) of \(U(d)\), and by the Pieri rule \(V_\lambda\) occurs in \(\C^d\otimes V_\eta\) only for \(\eta=\lambda-e_i\) with \(i\) admissible, and then once.
By \cref{thm:main} with \(k=1\), the fidelity \(\langle e_1,\Phi_\lambda(\pi_\lambda(X))e_1\rangle\) of such a convex combination is at most that of \(\Ec_{i_*(\lambda)}\).
The channel described in the corollary attains this bound in every block simultaneously, which gives \eqref{eq:Fopt}.
Sectors with \(s_\lambda(x)=0\) contribute zero.
\end{proof}

The same argument with \(P_k\) in place of \(\ketbra{e_1}\) proves the remark after \cref{cor:optimal}.
The value \eqref{eq:Fopt} is explicit: if \(X=\diag(x)\) with \(x_1\) the largest eigenvalue, then \cref{prop:branching} gives
\[
 F_{\mathrm{opt}}(X,n)=\sum_{\substack{\lambda\vdash n\\ \ell(\lambda)\le d}}\dim(\Mc_\lambda)\,f^{i_*(\lambda)}_{\lambda,1}(x).
\]

\section*{Use of AI tools}
The first author used AI to solve the problem of this paper on 24 July 2026, with ChatGPT 5.6 Sol (OpenAI).
The solution was subsequently polished and rewritten with later models by OpenAI and Anthropic.

\section*{Acknowledgements}
The authors thank Elias Theil and Shrigyan Brahmachari for useful discussions.
The first author would like to thank the Isaac Newton Institute for Mathematical Sciences, Cambridge, for support and hospitality during the programme \emph{Mathematics of many-body entanglement}, where work on this paper was undertaken.
This work was supported by EPSRC grant EP/Z000580/1.

\appendix

\section{Eigenvalues and eigenvectors of the diffusion}\label{app:diffusion}

We prove \cref{prop:eigenvalues,prop:heat}.
Our arguments use only It\^o calculus, L\'evy's characterization of Brownian motion, Girsanov's theorem, and the martingale representation theorem~\cite{RY99}, together with second-order perturbation theory for Hermitian matrices~\cite{Kato}.

\subsection{The matrix equation}

Put \(M_t=G_tX^{1/2}\), so that \(Y_t=M_t^*M_t\) and \(dM_t=2^{-1/2}dB_t\,M_t\).
The It\^o rule \(dB^*_t\,dB_t=d\,I\,dt\) gives
\begin{equation}
 dY_t=dN_t+\tfrac d2\,Y_t\,dt,\qquad dN_t=M_t^*\,dK_t\,M_t,\qquad K_t=\frac{B_t+B_t^*}{\sqrt2}.
 \label{eq:Ysde}
\end{equation}
The Hermitian process \(K\) has independent entries with \(d\langle K_{ab},K_{ef}\rangle_t=\delta_{af}\delta_{be}\,dt\).
A direct computation then gives \(d\langle N_{ab},N_{ef}\rangle_t=(Y_t)_{af}(Y_t)_{eb}\,dt\), which we use in the two forms
\begin{equation}
 dN\,A\,dN=\tr(AY)\,Y\,dt,
 \qquad
 d\langle\tr(A\,N),\tr(C\,N)\rangle=\tr(AYCY)\,dt,
 \label{eq:ito}
\end{equation}
valid for adapted matrix-valued processes \(A,C\).

\subsection{Spectral equations}

Let \(\zeta\) be the first time at which \(Y_t\) has a repeated eigenvalue; \(\zeta>0\) because \(X\) has a simple spectrum.
For \(t<\zeta\), let \(y_1>\cdots>y_d\) be the eigenvalues of \(Y_t\) and \(P_a=u_au_a^*\) the spectral projections, and set \(S_a=\sum_{b\neq a}P_b/(y_a-y_b)\).
These are smooth functions of \(Y\) on the open set of matrices with simple spectrum.
To second order in a Hermitian perturbation \(E\)~\cite[Ch.~II]{Kato},
\begin{align*}
 y_a(Y+E)&=y_a+\tr(P_aE)+\tr(P_aES_aE)+O(\|E\|^3),\\
 P_a(Y+E)&=P_a+S_aEP_a+P_aES_a+\bigl(S_aES_aEP_a+P_aES_aES_a+S_aEP_aES_a\\
 &\qquad-P_aEP_aES_a^2-S_a^2EP_aEP_a-P_aES_a^2EP_a\bigr)+O(\|E\|^3).
\end{align*}
Apply It\^o's formula with \(E=dY\).
The drift term \(\tfrac d2Y\,dt\) does not move the projections, since \(S_aYP_a=P_aYS_a=0\).
By \eqref{eq:ito}, every second-order term \(A\,dN\,C\,dN\,D\) becomes \(\tr(CY)\,AYD\,dt\).
Since \(P_aYS_a=S_aYP_a=0\), only the third and the sixth term of the projection expansion survive, and we obtain
\begin{align}
 dy_a&=\tr(P_a\,dN)+\Bigl(\tfrac d2y_a+\sum_{b\neq a}\frac{y_ay_b}{y_a-y_b}\Bigr)dt,
 \label{eq:dy}\\
 dP_a&=S_a\,dN\,P_a+P_a\,dN\,S_a+\sum_{b\neq a}\frac{y_ay_b}{(y_a-y_b)^2}\,(P_b-P_a)\,dt.
 \label{eq:dP}
\end{align}
By \eqref{eq:ito}, \(d\langle\tr(P_aN),\tr(P_bN)\rangle=\tr(P_aYP_bY)\,dt=\delta_{ab}\,y_a^2\,dt\).
Hence the processes
\[
 \beta_a(t)=\int_0^t\frac{\tr(P_a\,dN)}{y_a},\qquad t<\zeta,
\]
form a standard Brownian motion in \(\R^d\), by L\'evy's characterization; after \(\zeta\) we continue them by an independent Brownian motion.
It\^o's formula for \(z_a=\log y_a\), together with \(y_b/(y_a-y_b)=\tfrac12\coth((z_a-z_b)/2)-\tfrac12\), turns \eqref{eq:dy} into
\begin{equation}
 dz_a=d\beta_a+\frac12\sum_{b\neq a}\coth\frac{z_a-z_b}{2}\,dt,\qquad t<\zeta .
 \label{eq:radial}
\end{equation}

\subsection{Proof of the eigenvalue proposition}

Let \(C=\{z\in\R^d:z_1>\cdots>z_d\}\).
For \(\alpha\in\R^d\) put \(A_\alpha(z)=\det[e^{\alpha_bz_a}]_{a,b=1}^d\).
Each term of this determinant is an exponential of a linear form with gradient a permutation of \(\alpha\), so \(\Delta A_\alpha=\|\alpha\|^2A_\alpha\).
The function \(A_\alpha\) vanishes on \(\partial C\), where two rows coincide.
For \(\alpha=\delta\), the Vandermonde determinant gives \(A_\delta(z)=\prod_{a<b}2\sinh((z_a-z_b)/2)>0\) on \(C\), and \(\nabla\log A_\delta\) is the drift in \eqref{eq:radial}.
For \(\alpha=\kappa=\lambda+\delta\), the Weyl character formula gives \(A_\kappa=A_\delta\,s_\lambda(e^{z})>0\) on \(C\).
Moreover, for \(z\in C\) the rearrangement inequality bounds every term of \(A_\kappa(z)\) by \(e^{\kappa\cdot z}\), so
\begin{equation}
 0<A_\kappa(z)\le d!\,e^{\kappa\cdot z}\qquad(z\in C).
 \label{eq:rearr}
\end{equation}

Let \(Z\) be a standard Brownian motion started at \(z_0=\log x\in C\), with law \(\Pb^{\mathrm{BM}}\), and let \(\tau\) be its exit time from \(C\).
For \(\alpha\in\{\delta,\kappa\}\), It\^o's formula and \(\Delta A_\alpha=\|\alpha\|^2A_\alpha\) show that \(e^{-t\|\alpha\|^2/2}A_\alpha(Z_{t\wedge\tau})\) is a local martingale; it is a true martingale on \([0,T]\), being dominated by \(\sum_\sigma\sup_{t\le T}e^{\sum_a\alpha_{\sigma(a)}Z_a(t)}\), which is integrable.
Since \(A_\alpha(Z_\tau)=0\), the density
\[
 D^\alpha_T=\mathbf 1_{\tau>T}\,e^{-T\|\alpha\|^2/2}\,\frac{A_\alpha(Z_T)}{A_\alpha(z_0)}
\]
has mean one.
By Girsanov's theorem, under \(D^\alpha_T\,d\Pb^{\mathrm{BM}}\) the path \(Z\) solves \(dZ=dW+\nabla\log A_\alpha(Z)\,dt\) on \([0,T]\) for a Brownian motion \(W\), and stays in \(C\).
This change of measure is Doob's \(h\)-transform with \(h=A_\alpha\).

\emph{No collisions.}
The coefficients of \eqref{eq:radial} are smooth in \(C\), so \eqref{eq:radial} driven by \(\beta\) has a pathwise unique strong solution \(\tilde z\) up to its exit time from \(C\).
The \(h\)-transform with \(\alpha=\delta\) is a weak solution of the same equation that never leaves \(C\).
Both solutions are unique in law up to the exit time from \(C_\epsilon=\{z:\min_a(z_a-z_{a+1})>\epsilon\}\), where the coefficients are Lipschitz; letting \(\epsilon\to0\) shows that \(\tilde z\) never leaves \(C\) and that its law on \([0,T]\) is \(D^\delta_T\,d\Pb^{\mathrm{BM}}\).
Pathwise uniqueness gives \(z=\tilde z\) on \([0,\zeta)\).
On the event \(\{\zeta\le T\}\), the continuous path \(z\) reaches \(\partial C\) at time \(\zeta\), while \(\tilde z\) stays in \(C\); hence \(\Pb(\zeta\le T)=0\).
Therefore \(\zeta=\infty\) almost surely, the eigenvalues of \(Y_t\) stay distinct, and the law of \(z\) on \([0,T]\) is \(D^\delta_T\,d\Pb^{\mathrm{BM}}\).

\emph{The weighted law.}
Since \(s_\lambda(e^{Z_T})=A_\kappa(Z_T)/A_\delta(Z_T)\), the density of the law of \(z\) under \(\Pb_T\) with respect to \(\Pb^{\mathrm{BM}}\) is proportional to \(\mathbf 1_{\tau>T}e^{-T\|\delta\|^2/2}A_\kappa(Z_T)\).
Normalizing, it equals \(D^\kappa_T\), as claimed.
(As a by-product, \(\vartheta_\lambda(T)=e^{T(\|\kappa\|^2-\|\delta\|^2)/2}\).)

\emph{Linear separation.}
By \eqref{eq:rearr},
\[
 D^\kappa_T\le\frac{d!\,e^{\kappa\cdot z_0}}{A_\kappa(z_0)}\;e^{\kappa\cdot(Z_T-z_0)-T\|\kappa\|^2/2},
\]
and the last factor is the Girsanov density of Brownian motion with drift \(\kappa\).
Under that measure \(Z_T/T\to\kappa\) in probability, so the same holds under \(D^\kappa_T\,d\Pb^{\mathrm{BM}}\), which is \eqref{eq:drifts}.
\hfill\(\square\)

\subsection{Proof of the eigenvector proposition}

Let \(p_a(t)=\tr(QP_a(t))=\|Qu_a(t)\|^2\).
By \eqref{eq:dP},
\[
 dp_a=dL_a+\sum_{b\neq a}c_{ab}(p_b-p_a)\,dt,
 \qquad
 dL_a=\tr(\Xi_a\,dN),\quad \Xi_a=P_aQS_a+S_aQP_a,
\]
where \(c_{ab}=y_ay_b/(y_a-y_b)^2=1/(4\sinh^2((z_a-z_b)/2))\).

\emph{Orthogonality of the noises.}
By \eqref{eq:ito}, \(d\langle L_a,\beta_e\rangle=y_e^{-1}\tr(\Xi_aYP_eY)\,dt=y_e\tr(P_e\Xi_a)\,dt\).
This vanishes, because \(P_eP_aQS_a\) and \(P_eS_aQP_a\) have zero trace: the first is nonzero only for \(e=a\), and \(\tr(P_aQS_a)=\tr(S_aP_aQ)=0\); the second is handled in the same way.

\emph{Conditioning.}
Let \(\epsilon>0\) and let \(\sigma_\epsilon\) be the first time at which \(\min_a(z_a-z_{a+1})\le\epsilon\).
Before \(\sigma_\epsilon\), all \(c_{ab}\) are bounded by \(1/(4\sinh^2(\epsilon/2))\), and the quadratic variation of \(L_a\), equal to \(\tr(\Xi_aY\Xi_aY)\,dt\), is bounded in the same way.
Hence \(L_a(\cdot\wedge\sigma_\epsilon)\) is a square-integrable martingale.
The path \(z\) is a measurable function of \(\beta\), as the strong solution of \eqref{eq:radial}, and conversely \(\beta\) is determined by \(z\) through \eqref{eq:radial}; thus \(\Fc^z_T=\Fc^\beta_T\).
Let \(F\) be a bounded \(\Fc^\beta_T\)-measurable random variable.
By the martingale representation theorem in the filtration of \(\beta\), \(F=\E F+\sum_e\int_0^T\psi_e\,d\beta_e\) for predictable \(\psi_e\) with \(\E\int_0^T\psi_e^2\,dt<\infty\).
For \(t\le T\), the orthogonality of the noises gives
\[
 \E\bigl[F\,L_a(t\wedge\sigma_\epsilon)\bigr]=\sum_e\E\int_0^{t\wedge\sigma_\epsilon}\psi_e\,d\langle\beta_e,L_a\rangle=0 .
\]
The stopping time \(\sigma_\epsilon\) is \(\Fc^z_T\)-measurable on the event \(\Omega_\epsilon=\{\sigma_\epsilon>T\}\in\Fc^z_T\), on which the stopped and unstopped processes agree.
Taking \(F\) of the form \(F'\mathbf 1_{\Omega_\epsilon}\) shows that \(\E[L_a(t)\mid\Fc^z_T]=0\) almost surely on \(\Omega_\epsilon\).
On \(\Omega_\epsilon\) the rates \(c_{ab}(s)\) are \(\Fc^z_T\)-measurable and bounded, so conditional Fubini gives
\[
 h_a(t)=h_a(0)+\int_0^t\sum_{b\neq a}c_{ab}(s)\bigl(h_b(s)-h_a(s)\bigr)\,ds
 \qquad\text{almost surely on }\Omega_\epsilon,
\]
simultaneously for all rational \(t\in[0,T]\), and by continuity for all \(t\).
Since there are no collisions, \(\bigcup_{\epsilon>0}\Omega_\epsilon\) has full probability.
The integrand is continuous, so \(h\) is continuously differentiable and solves \eqref{eq:heat}.
\hfill\(\square\)

\end{document}